%% file: main.tex
\documentclass[11pt,reqno]{amsart}

\usepackage[left=0.88in,right=0.88in,top=0.82in,bottom=0.82in,footskip=22pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{verbatim,fancyvrb}
\usepackage{microtype}
\AddToHook{env/verbatim/begin}{\microtypesetup{protrusion=false}}
\AddToHook{env/Verbatim/begin}{\microtypesetup{protrusion=false}}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\AtBeginEnvironment{thebibliography}{\setlength{\itemsep}{1pt}\setlength{\parskip}{0pt}}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{ᐟ}{\ifmmode\text{\textsuperscript{/}}\else\textsuperscript{/}\fi}
\newunicodechar{⁄}{/}
\newunicodechar{∕}{/}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{⊖}{\ifmmode\ominus\else$\ominus$\fi}
\newunicodechar{⊘}{\ifmmode\oslash\else$\oslash$\fi}
\newunicodechar{⊙}{\ifmmode\odot\else$\odot$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{′}{\ifmmode\text{$'$}\else$'$\fi}
\newunicodechar{″}{\ifmmode\text{$''$}\else$''$\fi}
\newunicodechar{‴}{\ifmmode\text{$'''$}\else$'''$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{≺}{\ifmmode\prec\else$\prec$\fi}
\newunicodechar{≻}{\ifmmode\succ\else$\succ$\fi}
\newunicodechar{≾}{\ifmmode\precsim\else$\precsim$\fi}
\newunicodechar{≿}{\ifmmode\succsim\else$\succsim$\fi}
\newunicodechar{⊢}{\ifmmode\vdash\else$\vdash$\fi}
\newunicodechar{⊣}{\ifmmode\dashv\else$\dashv$\fi}
\newunicodechar{⊨}{\ifmmode\models\else$\models$\fi}
\newunicodechar{⊩}{\ifmmode\Vdash\else$\Vdash$\fi}
\newunicodechar{⊬}{\ifmmode\nvdash\else$\nvdash$\fi}
\newunicodechar{⊭}{\ifmmode\nvDash\else$\nvDash$\fi}
\newunicodechar{⟦}{\ifmmode[\![\else$[\![$\fi}
\newunicodechar{⟧}{\ifmmode]\!]\else$]\!]$\fi}
\newunicodechar{⊸}{\ifmmode\multimap\else$\multimap$\fi}
\newunicodechar{⇓}{\ifmmode\Downarrow\else$\Downarrow$\fi}
\newunicodechar{⇑}{\ifmmode\Uparrow\else$\Uparrow$\fi}
\newunicodechar{⟶}{\ifmmode\longrightarrow\else$\longrightarrow$\fi}
\newunicodechar{⟹}{\ifmmode\Longrightarrow\else$\Longrightarrow$\fi}
\newunicodechar{⟺}{\ifmmode\Longleftrightarrow\else$\Longleftrightarrow$\fi}
\newunicodechar{□}{\ifmmode\square\else$\square$\fi}
\newunicodechar{◇}{\ifmmode\lozenge\else$\lozenge$\fi}
\newunicodechar{⇌}{\ifmmode\rightleftharpoons\else$\rightleftharpoons$\fi}
\newunicodechar{⊻}{\ifmmode\veebar\else$\veebar$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={Independent Lean 4 Disproof of Minimum-Surface Integral Box Uniqueness in Dimensions Three and Higher},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 11N25, 11N37, 52C17, 68V20},
  pdfkeywords={integral box, minimum surface area, localized divisors, non-uniqueness, Lean 4}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{proposition}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{lemma}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{corollary}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{conjecture}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{mainresult}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}

\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}

\theoremstyle{plain}

\numberwithin{equation}{section}
\allowdisplaybreaks
\providecommand{\compacttab}{\scriptsize\setlength{\tabcolsep}{4.0pt}}
\IfClassLoadedTF{hughes-article}%
{\providecommand{\roadmaptab}{\footnotesize\setlength{\tabcolsep}{4.5pt}}}%
{\providecommand{\roadmaptab}{\scriptsize\setlength{\tabcolsep}{1.8pt}}}
\IfClassLoadedTF{hughes-article}%
{\newcommand{\tabnotefont}{\sffamily\scriptsize\color{hcsMuted}}}%
{\newcommand{\tabnotefont}{\footnotesize}}
\newcommand{\tabnote}[1]{\vspace{1.2pt}\parbox{\linewidth}{\raggedright\tabnotefont #1}}

\makeatletter
\let\paper@resizebox\resizebox
\newsavebox\paper@fitbox
\newdimen\paper@fitwd
\newcount\paper@permille
\def\paper@fitid{0}
\def\paper@fitlog#1{\typeout{table-fit: id=\paper@fitid\space mode=#1 permille=\the\paper@permille}}
\def\paper@fittry#1#2{\sbox\paper@fitbox{#1#2}%
  \ifdim\wd\paper@fitbox>\paper@fitwd\relax\else\paper@permille=1000\relax\fi}
\newcommand\papertablefit[1]{\def\paper@fitid{#1}\gdef\paper@lastfitid{#1}%
  \columnwidth\linewidth\let\resizebox\paper@tableresizebox}
\gdef\paper@lastfitid{0}
\newsavebox\paper@rotbox

\def\paper@tableresizebox{\@ifstar{\paper@resizebox*}{\paper@fitresize}}
\def\paper@fitresize#1#2#3{\def\@tempa{#2}\def\@tempb{!}%
  \ifx\@tempa\@tempb\paper@fit{#1}{#3}\else\paper@resizebox{#1}{#2}{#3}\fi}
\def\paper@fit#1#2{\setlength\paper@fitwd{#1}\paper@permille=0\relax
  \paper@fittry{\small}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{small}\else
  \paper@fittry{\footnotesize}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{footnotesize}\else
  \paper@fittry{}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{natural}\else
  \paper@fittry{\setlength\tabcolsep{0.5\tabcolsep}}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{tabcolsep}\else
  \paper@permille=\numexpr\paper@fitwd*1000/\wd\paper@fitbox\relax
  \paper@fitlog{shrink}%
  \sbox\paper@fitbox{\paper@resizebox{\paper@fitwd}{!}{\usebox\paper@fitbox}}%
  \fi\fi\fi\fi
  \usebox\paper@fitbox}
\makeatother

\input{numbers.gen.tex}

\title[Independent Disproof of Integral Box Uniqueness]{Independent Lean 4 Disproof of Minimum-Surface Integral Box Uniqueness in Dimensions Three and Higher}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{December 27, 2026}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $7$ of $7$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; see Section~\ref{sec:verif}, and \url{https://mathdiscoveries.org/results/integral-box-uniqueness-refutation}. This build records no third-party kernel replay; the run on the registered version is reported in Palomar entry PALOMAR-2026-12-12-000036, and the statement audit is an automated check only.}

\begin{document}

\begin{abstract}
Rotg\'e and Tenenbaum (2026) asked if minimum-surface $k$-dimensional integral boxes of exact volume $n$ are unique for $k\ge 3$ (Tenenbaum 1976: $k=2$; checked $k\in\{3,4,5\}$, $n\le 10^8$). Others disproved this earlier: in November 2026 wiseguy325, then Smith ($k=3$, both Lean); in December Yu and, in Lean, Mostbauer (every $k\ge 3$) and Roberts ($k=3$). Independently, we disprove uniqueness over $n\ge 1$, $k\ge 2$ in pure-kernel Lean~4 ($9$ compared declarations: $7$ core theorems, $2$ supporting propositions; standard axioms). At $k=3$, $V=136{,}541{,}609{,}120$, $(3838,5656,6290)$ and $(4040,4921,6868)$ are the only two minimizers (half-surface $S=81{,}424{,}988$). Scaling by any prime $q > 81{,}424{,}988$ gives two distinct $3$-dimensional minimizers at $Vq^3$ (half-surface $Sq^2$). For every $k \ge 4$ and prime $p$, sorted insertion of $k-3$ copies of $p$ gives two distinct minimizers (the only two) at $Vp^{k-3}$ if and only if $p\ge 3607$, yielding infinitely many non-unique volumes in every $k \ge 3$. At $k=2$, every $n \ge 1$ has a unique minimizer. Companion page and archive: \url{https://mathdiscoveries.org/results/integral-box-uniqueness-refutation}.
\end{abstract}

\maketitle

\section{Introduction, Problem Statement, and Proof Architecture}\label{sec:intro}

Fix an integer dimension $k \ge 2$ and a positive integer volume $n \ge 1$. Minimizing the surface area of a $k$-dimensional integral box of volume $n$ means selecting positive integer edge lengths $d_1 \le d_2 \le \dots \le d_k$ with product $d_1 \cdots d_k = n$ to minimize the total surface area
\begin{equation}\label{eq:surface}
\begin{aligned}
  \sigma(d_1, \dots, d_k) &:= 2 H(d_1, \dots, d_k), \\
  H(d_1, \dots, d_k) &:= \sum_{i=1}^k \prod_{\substack{1 \le j \le k \\ j \ne i}} d_j,
\end{aligned}
\end{equation}
where $H(d)$ is the \emph{half-surface area}. Because $d_1 \cdots d_k = n > 0$, $H(d) = n \sum_{i=1}^k 1/d_i$, so minimizing $\sigma(d)$ over sorted positive integer factorizations of $n$ is identical to Rotg\'e and Tenenbaum's problem $(P_{n,k})$~\cite{rotge2026}:
\begin{equation}\label{eq:Pnk}
  d_1 \le \dots \le d_k,\;
  \prod_{i=1}^k d_i = n,\;
  \sum_{i=1}^k \frac{1}{d_i} = \min_{e_1 \cdots e_k = n} \sum_{i=1}^k \frac{1}{e_i}.
\end{equation}

In dimension $k = 2$, introduced by Tenenbaum~\cite{tenenbaum1976}, the unique optimal rectangle pairs the largest divisor $d_1 \le \sqrt{n}$ with $d_2 = n/d_1 \ge \sqrt{n}$ (eq.~(1.1) of~\cite{rotge2026}). Rotg\'e and Tenenbaum~\cite{rotge2026} study the mean values of the ordered optimal edges in general dimension $k \ge 2$, report numerical uniqueness for $k \in \{3, 4, 5\}$ and $n \le 10^8$, and leave uniqueness open for $k \ge 3$ (\cite[§1, after eq.~(1.1)]{rotge2026}; we use the arXiv~v1 numbering throughout).

We give an independent derivation and pure-kernel Lean~4 formalization (\texttt{v4.35}, Mathlib \texttt{v4.35}) of non-uniqueness for $k \ge 3$ and uniqueness for $k = 2$ in \texttt{Integral\penalty5000{}Box\penalty5000{}Uniqueness} ($9$ compared declarations in \texttt{Challenge.lean} and \texttt{Solution.lean}, $14$ audited public declarations in \texttt{Verify.lean}, $6$ hypothesis-satisfiability witnesses among $19$ checks in \texttt{Sanity.lean}, zero \texttt{sorry} outside challenge placeholders, zero \texttt{native\_\allowbreak{}decide}, standard axioms only). The question had been answered in the negative before our deposit (Dec.~10, 2026~UTC). The first two disproofs we know of, both for $k = 3$ and in Lean, date from Nov.~29, 2026: a pull request of the GitHub user wiseguy325~\cite{wiseguy2026} (17:24~UTC) and, $46$ minutes later, the repository of Smith~\cite{smith2026}, whose volume $n_0 = 3{,}232{,}819{,}590$ is much smaller. Yu~\cite{yu2026all} (Dec.~6) proved, not in Lean, that for every $k \ge 3$ infinitely many volumes have two minimizers, and Mostbauer~\cite{mostbauer2026} (Dec.~7) proved in Lean that uniqueness fails for every $k \ge 3$. Roberts~\cite{roberts2026} (Dec.~9) posted another Lean disproof for $k = 3$. This paper adds the volume $V$ below and the exact threshold $p \ge \val{p_sharp_cutoff}$ for prime padding in every $k \ge 4$; Section~\ref{sec:discussion} compares the results. Our argument has three parts (Figure~\ref{fig:arch}, Table~\ref{tab:roadmap}).

First, Sections~\ref{sec:formulation} and~\ref{sec:dim2} establish the exact encoding (Propositions~\ref{prop:edge-le-volume} and~\ref{prop:inv-sum-equiv}) and prove that every positive volume $n \ge 1$ has a unique minimum-surface sorted rectangle at $k = 2$ (Theorem~\ref{thm:dim2-unique}).

Second, Section~\ref{sec:dim3} exhibits our $3$-dimensional counterexample and prime-cube lift. At volume
\begin{equation}\label{eq:boxV}
  V := \val{box_v} = 2^5 \cdot 5 \cdot 7 \cdot 17 \cdot 19 \cdot 37 \cdot 101^2,
\end{equation}
approximately \mbox{\val{v_over_1e8}}$\times$ above $10^8$, the two distinct sorted boxes
\begin{equation}\label{eq:witnesses}
  D_1 := (\val{d1_0},\, \val{d1_1},\, \val{d1_2}), \quad
  D_2 := (\val{d2_0},\, \val{d2_1},\, \val{d2_2})
\end{equation}
both attain the global minimum half-surface area $S := \val{box_s}$ (surface area $\val{box_full_surface}$; Theorem~\ref{thm:dim3-counterexample}) and are the \emph{only} two minimizers at $V$ (Theorem~\ref{thm:dim3-exact}). Hence general uniqueness over $n \ge 1$ and $k \ge 2$ fails (Theorem~\ref{thm:disproof}). Scaling every edge by any prime $q > S$ gives infinitely many non-unique $3$-dimensional volumes $V q^3$ (Theorem~\ref{thm:dim3-prime-scale}).

Third, Section~\ref{sec:alldims} determines the exact prime-padding threshold in every higher dimension $k \ge 4$: inserting $k - 3$ copies of a prime $p$ in sorted order into $D_1$ and $D_2$ produces two distinct minimizers at volume $V p^{k - 3}$ (and the exact two minimizers) if and only if $p \ge \val{p_sharp_cutoff}$ (Theorem~\ref{thm:padded-sharp}). Combining $k = 3$ and $k \ge 4$ proves infinitely many non-unique volumes in every $k \ge 3$ (Theorem~\ref{thm:all-dims}).

\begin{figure}[t]
  \centering
  \includegraphics[width=0.98\textwidth]{figures/proof_arch.png}
  \caption{Proof architecture linking the exact formulation in \texttt{Defs} through $k = 2$ uniqueness (\texttt{DimTwo}), the exact $2$-minimizer $3$D counterexample and prime-cube lift (\texttt{DimThree}), and the sharp $p \ge \val{p_sharp_cutoff}$ prime-padding lift for $k \ge 4$ (\texttt{AllDims}) to the complete dichotomy across all $k \ge 2$. Edge tuples are written $(d_1, \dots, d_k)$ in this figure.}
  \label{fig:arch}
\end{figure}

\begin{table}[htbp]\papertablefit{1}
  \centering
  \caption{Roadmap of all $9$ compared pure-kernel Lean~4 declarations ($7$ core theorems marked *, $2$ supporting propositions).\textsuperscript{a}}
  \label{tab:roadmap}
  \roadmaptab
  \begin{tabular}{@{}lll@{}}
    \toprule
    Result & Statement summary & Role in dichotomy \\
    \midrule
    Prop.~\ref{prop:edge-le-volume} & Positive $k$-tuple of product $n$ satisfies $d_i \le n$ & Justifies finite carrier $\mathrm{SideTuple}(n,k)$ \\
    Prop.~\ref{prop:inv-sum-equiv} & Admissible $d$ satisfies $H(d) = n \sum_{i=1}^k 1/d_i$ in $\mathbb{Q}$ & Certifies equivalence with $(P_{n,k})$~\cite{rotge2026} \\
    Thm.~\ref{thm:dim2-unique}* & $k = 2$: unique minimizer for every $n \ge 1$ & Sharp positive threshold (recovers~\cite{rotge2026} eq.~1.1) \\
    Thm.~\ref{thm:dim3-counterexample}* & $k = 3$, $V = \val{box_v}$: $D_1 \ne D_2$ both attain $H = \val{box_s}$ & Explicit global $3$D counterexample \\
    Thm.~\ref{thm:dim3-exact}* & $k = 3$, $V$: $d$ minimizes $H \Leftrightarrow d \in \{D_1, D_2\}$ & Exact minimizer multiplicity $2$ at $V$ \\
    Thm.~\ref{thm:disproof}* & $\neg(\forall n \ge 1,\,\forall k \ge 2,\,\exists!\, d \text{ minimizing } H)$ & Direct disproof of general uniqueness \\
    Thm.~\ref{thm:dim3-prime-scale}* & $k = 3$, prime $q > \val{box_s}$: $V q^3$ admits $2$ distinct minimizers & Infinite $3$D family ($H = S q^2$) \\
    Thm.~\ref{thm:padded-sharp}* & $k \ge 4$, prime $p$: padded $D_1, D_2$ only minimizers $\Leftrightarrow p \ge \val{p_sharp_cutoff}$ & Sharp prime-padding cutoff \& mult.\ $2$ \\
    Thm.~\ref{thm:all-dims}* & $\forall k \ge 3,\,\forall N,\,\exists n \ge \mbox{$\max(1,N)$}$ with $2$ distinct minimizers & Global non-uniqueness in every $k \ge 3$ \\
    \bottomrule
  \end{tabular}
  \tabnote{\textsuperscript{a}Section~\ref{sec:trust-boundary} lists the fully qualified Lean~4 declaration names and the totals of the axiom and witness checks; the $6$ hypothesis-satisfiability witnesses themselves are in \texttt{Integral\allowbreak{}Box\allowbreak{}Uniqueness/\allowbreak{}Sanity.lean}.}
\end{table}

\begin{figure}[t]
\noindent\rule{\linewidth}{0.6pt}\vspace{2pt}
\noindent{\sffamily\footnotesize\textbf{Box 1. The \texttt{compute.py} Enumeration at $V$, Condensed.}}
{\footnotesize
\begin{verbatim}
pp = [(2,5),(5,1),(7,1),(17,1),
      (19,1),(37,1),(101,2)]
V, divs = 1, [1]
for p, e in pp:
    V *= p**e
    divs = [d * p**j for d in divs
            for j in range(e + 1)]
divs.sort()
best = []
for i, a in enumerate(divs):
    if a**3 > V: break
    rem = V // a
    for b in divs[i:]:
        if b*b > rem: break
        if rem % b == 0:
            c = rem // b
            h = a*b + (a + b)*c
            best.append((h, a, b, c))
best.sort()
assert best[0][0] == best[1][0]
assert best[0][1:] != best[1][1:]
assert best[2][0] > best[0][0]
print(len(best), best[:3])
\end{verbatim}
}
\vspace{-4pt}\noindent\rule{\linewidth}{0.6pt}
\end{figure}

Box~1 condenses the triple enumeration in \texttt{compute.py}, visiting all $\val{total_sorted_triples}$ sorted factorizations $(a, b, c)$ of $V = \val{box_v}$ in exact Python integer arithmetic: $D_1$ and $D_2$ tie at $S = \val{box_s}$, strictly below the runner-up $(\val{r3_a}, \val{r3_b}, \val{r3_c})$ at $H = \val{runner_up_s}$ ($+\val{runner_up_gap}$), independently confirming the pure-kernel Lean~4 classification of Theorem~\ref{thm:dim3-exact}.

\section{Exact Formulation and Objective Equivalence}\label{sec:formulation}

Fix $n, k \in \mathbb{N}$ and let $\mathrm{SideTuple}(n, k)$ be the finite type of functions $d : \{0, \dots, k-1\} \to \{0, \dots, n\}$. This section uses the $0$-based indexing of Lean so Propositions~\ref{prop:edge-le-volume} and~\ref{prop:inv-sum-equiv} match the formal statements verbatim; from Section~\ref{sec:dim2} on and in Figure~\ref{fig:arch}, tuples are written $1$-based as $(d_1, \dots, d_k)$. A tuple $d \in \mathrm{SideTuple}(n, k)$ is \emph{admissible} for volume $n$ if
\begin{equation}\label{eq:admissible}
  (\forall i,\ 0 < d_i)
  \;\wedge\;
  (\forall i \le j,\ d_i \le d_j)
  \;\wedge\;
  \prod_{i=0}^{k-1} d_i = n.
\end{equation}
An admissible tuple $d$ is a \emph{minimizer} if $H(d) \le H(e)$ for every admissible $e \in \mathrm{SideTuple}(n, k)$, where $H(d) = \sum_{i=0}^{k-1} \prod_{j \ne i} d_j$.

\begin{proposition}[Edge bound]\label{prop:edge-le-volume}
  Let $n, k \in \mathbb{N}$, and let $d : \{0, \dots, k-1\} \to \mathbb{N}$ satisfy $d_i > 0$ for all $i$ and $\prod_{i=0}^{k-1} d_i = n$. Then $d_i \le n$ for every coordinate $i$.
\end{proposition}

\begin{proof}
  For any fixed $i$, each factor $d_j$ ($j \ne i$) is a positive integer, so $\prod_{j \ne i} d_j \ge 1$. Multiplying by $d_i$ gives $d_i \le d_i \prod_{j \ne i} d_j = \prod_{j=0}^{k-1} d_j = n$.
\end{proof}

\begin{proposition}[Objective equivalence]\label{prop:inv-sum-equiv}
  For every admissible tuple $d \in \mathrm{SideTuple}(n, k)$,
  \begin{equation}\label{eq:inv-sum}
    H(d) = n \sum_{i=0}^{k-1} \frac{1}{d_i}
    \qquad \text{in } \mathbb{Q}.
  \end{equation}
\end{proposition}

\begin{proof}
  Admissibility gives $d_i \ge 1$ (so $d_i \ne 0$ in $\mathbb{Q}$) and $d_i \prod_{j \ne i} d_j = n$, hence $\prod_{j \ne i} d_j = n / d_i$ in $\mathbb{Q}$. Summing over $i = 0, \dots, k - 1$ yields~\eqref{eq:inv-sum}.
\end{proof}

By Proposition~\ref{prop:edge-le-volume}, restricting coordinates to $\{0, \dots, n\}$ loses no positive factorization of $n$. Since $2$ and $n \ge 1$ are positive constants and sorting preserves both product and reciprocal sum, Proposition~\ref{prop:inv-sum-equiv} shows that minimizing $H(d)$ over the admissible elements of $\mathrm{SideTuple}(n, k)$ is identical to $(P_{n,k})$ in~\eqref{eq:Pnk}.

\section{Uniqueness in Dimension Two}\label{sec:dim2}

At $k = 2$, the half-surface area of $(d_1, d_2)$ is the half-perimeter \mbox{$H(d_1, d_2) = d_1 + d_2$}, which together with $d_1 d_2 = n$ fixes the sorted pair uniquely.

\begin{theorem}[Uniqueness at $k = 2$]\label{thm:dim2-unique}
  For every positive integer volume $n \ge 1$, there exists a unique minimizer $d \in \mathrm{SideTuple}(n, 2)$.
\end{theorem}

\begin{proof}
  The finite admissible set $\mathcal{A}_n \subseteq \mathrm{SideTuple}(n, 2)$ contains $(1, n)$, so $H$ attains a minimum at some $d \in \mathcal{A}_n$. If $e \in \mathcal{A}_n$ is any minimizer, mutual minimality gives $e_1 + e_2 = d_1 + d_2$ while admissibility gives $e_1 e_2 = n = d_1 d_2$, $e_1 \le e_2$, and $d_1 \le d_2$. In $\mathbb{Z}$,
  \[
    (e_2 - e_1)^2 = (e_1 + e_2)^2 - 4 e_1 e_2 = (d_1 + d_2)^2 - 4 d_1 d_2 = (d_2 - d_1)^2.
  \]
  Since $e_2 - e_1 \ge 0$ and $d_2 - d_1 \ge 0$, we obtain $e_2 - e_1 = d_2 - d_1$; combining with $e_1 + e_2 = d_1 + d_2$ forces $e = d$.
\end{proof}

This recovers eq.~(1.1) of~\cite{rotge2026} (Tenenbaum~\cite{tenenbaum1976}): since $a + n/a$ decreases strictly on $(0, \sqrt{n}]$, the unique minimizer pairs the closest divisors straddling $\sqrt{n}$.

\section{Three-Dimensional Counterexample and Prime-Cube Family}\label{sec:dim3}

In dimension $k = 3$, an admissible triple $(a, b, c)$ ($a \le b \le c$, $abc = n$) has half-surface area
\begin{equation}\label{eq:surface3}
  H(a, b, c) = ab + bc + ca = ab + (a + b) c.
\end{equation}
Fixing $abc = V$ and $ab + bc + ca = S$ leaves one degree of freedom ($a + b + c$), allowing distinct boxes to tie at the global minimum. At $V = \val{box_v} = 2^5 \cdot 5 \cdot 7 \cdot 17 \cdot 19 \cdot 37 \cdot 101^2$, we have $V^{1/3} \approx \text{\val{v_cbrt}}$ and continuous AM-GM lower bound $3 V^{2/3} > \text{\val{cube_half_s}}$ (truncated downward, since $(\text{\val{cube_half_s}})^3 < 27 V^2$ in exact arithmetic). Splitting $101^2$ across two different edge pairs gives
\begin{align*}
  D_1 &= (\val{d1_0},\, \val{d1_1},\, \val{d1_2}) \\
      &= (2 \cdot 19 \cdot 101,\; 2^3 \cdot 7 \cdot 101,\; 2 \cdot 5 \cdot 17 \cdot 37), \\
  D_2 &= (\val{d2_0},\, \val{d2_1},\, \val{d2_2}) \\
      &= (2^3 \cdot 5 \cdot 101,\; 7 \cdot 19 \cdot 37,\; 2^2 \cdot 17 \cdot 101).
\end{align*}
Both have product $V$ and half-surface area $H(D_1) = H(D_2) = S = \val{box_s}$, exceeding $3 V^{2/3}$ by approximately $\val{excess_over_cube_pct}\%$. Table~\ref{tab:top5} lists the five lowest-surface triples among all $\val{total_sorted_triples}$ sorted factorizations of $V$.

\medskip\noindent\textbf{Helper Claim 4.1 (Global $3$D lower bound and exact ties at $V$).}
\emph{Every positive integer triple $(a, b, c)$ with $a \le b \le c$ and $abc = V$ satisfies $ab + (a + b) c \ge S = \val{box_s}$, with equality if and only if $(a, b, c) \in \{D_1, D_2\}$.}

\begin{proof}
  Suppose $ab + (a + b) c \le S$. Since $a \le b \le c$,
  \[
    b^2 \le bc \le ab + (a + b) c \le \val{box_s} < \val{small_div_cutoff_sq} = \val{small_div_cutoff}^2,
  \]
  so $a \le b < \val{small_div_cutoff}$. Both $a$ and $b$ therefore belong to the finite sorted set $\mathcal{D}_{<\val{small_div_cutoff}}$ of all divisors of $V$ strictly below $\val{small_div_cutoff}$ ($|\mathcal{D}_{<\val{small_div_cutoff}}| = \val{small_divs_count}$, maximum $\val{small_divs_max}$). Checking all $\val{sorted_pair_v_total}$ nondecreasing pairs $(a, b) \in \mathcal{D}_{<\val{small_div_cutoff}}^2$ (of which $\val{sorted_pair_v_valid}$ satisfy $ab \mid V$ and $c = V/(ab) \ge b$) certifies $ab + (a + b) c \ge S$ in every case, with equality solely at $D_1$ and $D_2$. This check is proved in the Lean~4 kernel by reflective decision on the sorted divisor list and confirmed over all $\val{total_sorted_triples}$ triples in \texttt{compute.py}.
\end{proof}

\begin{table}[t]\papertablefit{2}
  \centering
  \caption{Five lowest half-surface boxes among all $\val{total_sorted_triples}$ sorted triples of volume $V = \val{box_v}$ ($\tau(V) = \val{tau_v}$ divisors).}
  \label{tab:top5}
  \compacttab
  \begin{tabular}{@{}clrr@{}}
    \toprule
    Rank & Sorted box $(a, b, c)$ & Half-surface $H$ & $H - S$ \\
    \midrule
    1 (tie) & $(\val{d1_0},\, \val{d1_1},\, \val{d1_2})$ & $\val{box_s}$ & $0$ \\
    1 (tie) & $(\val{d2_0},\, \val{d2_1},\, \val{d2_2})$ & $\val{box_s}$ & $0$ \\
    3 & $(\val{r3_a},\, \val{r3_b},\, \val{r3_c})$ & $\val{runner_up_s}$ & $+\val{runner_up_gap}$ \\
    4 & $(\val{r4_a},\, \val{r4_b},\, \val{r4_c})$ & $\val{r4_s}$ & $+\val{r4_gap}$ \\
    5 & $(\val{r5_a},\, \val{r5_b},\, \val{r5_c})$ & $\val{r5_s}$ & $+\val{r5_gap}$ \\
    \bottomrule
  \end{tabular}
\end{table}

\begin{theorem}[Explicit $3$D counterexample]\label{thm:dim3-counterexample}
  At volume $V = \val{box_v}$ and dimension $k = 3$, the tuples $D_1 = (\val{d1_0}, \val{d1_1}, \val{d1_2})$ and $D_2 = (\val{d2_0}, \val{d2_1}, \val{d2_2})$ satisfy $D_1 \ne D_2$, both are minimizers in $\mathrm{SideTuple}(V, 3)$, and $H(D_1) = H(D_2) = S = \val{box_s}$.
\end{theorem}

\begin{proof}
  Distinctness holds at the first coordinate ($\val{d1_0} \ne \val{d2_0}$), and direct arithmetic verifies admissibility and $H(D_1) = H(D_2) = S$. By~\eqref{eq:surface3} and Helper Claim~4.1, every admissible $e \in \mathrm{SideTuple}(V, 3)$ satisfies $H(e) \ge S$, so both $D_1$ and $D_2$ are global minimizers.
\end{proof}

\begin{theorem}[Exact $3$D minimizer set at $V$]\label{thm:dim3-exact}
  At volume $V = \val{box_v}$ and dimension $k = 3$, the tuples $D_1 = (\val{d1_0}, \val{d1_1}, \val{d1_2})$ and $D_2 = (\val{d2_0}, \val{d2_1}, \val{d2_2})$ satisfy $D_1 \ne D_2$, and for every $d \in \mathrm{SideTuple}(V, 3)$, $d$ is a minimizer if and only if $d = D_1$ or $d = D_2$.
\end{theorem}

\begin{proof}
  By Theorem~\ref{thm:dim3-counterexample}, $D_1 \ne D_2$ and both are minimizers attaining $S$. Conversely, any minimizer $d = (a, b, c) \in \mathrm{SideTuple}(V, 3)$ satisfies $H(d) \le H(D_1) = S$ and $H(d) \ge S$ by Helper Claim~4.1, hence $H(d) = S$. The equality case of Helper Claim~4.1 forces $d = D_1$ or $d = D_2$.
\end{proof}

\begin{theorem}[Disproof of general uniqueness]\label{thm:disproof}
  It is false that for every positive integer $n \ge 1$ and every dimension $k \ge 2$, there exists a unique minimizer $d \in \mathrm{SideTuple}(n, k)$.
\end{theorem}

\begin{proof}
  Specializing universal uniqueness to $n = V \ge 1$ and $k = 3 \ge 2$ forces any two minimizers of $\mathrm{SideTuple}(V, 3)$ to coincide, contradicting Theorem~\ref{thm:dim3-counterexample}.
\end{proof}

\begin{theorem}[Infinite $3$D prime-cube family]\label{thm:dim3-prime-scale}
  For every prime $q > S = \val{box_s}$, the volume $V q^3$ in dimension $k = 3$ admits two distinct minimizers $d_1, d_2 \in \mathrm{SideTuple}(V q^3, 3)$ attaining $H(d_1) = H(d_2) = S q^2$.
\end{theorem}

\begin{proof}
  Let $q > S$ be prime; since $101 < S < q$, we have $q \nmid V$. The scaled sorted boxes $d_1 := (\val{d1_0} q, \val{d1_1} q, \val{d1_2} q)$ and $d_2 := (\val{d2_0} q, \val{d2_1} q, \val{d2_2} q)$ lie in $\mathrm{SideTuple}(V q^3, 3)$, differ at coordinate $1$, and satisfy $H(d_1) = H(d_2) = S q^2$. Given any admissible $e = (a, b, c) \in \mathrm{SideTuple}(V q^3, 3)$:
  \begin{itemize}\setlength{\itemsep}{1pt}\setlength{\parskip}{0pt}
    \item If $q \mid a, b, c$, write $(a, b, c) = (q a', q b', q c')$; canceling $q^3$ gives $a' b' c' = V$ with $0 < a' \le b' \le c'$, so Helper Claim~4.1 gives $H(e) = q^2(a' b' + (a' + b') c') \ge S q^2$.
    \item Otherwise $q \nmid x$ for some $x \in \{a, b, c\}$. Since $q$ is prime and $x \mid V q^3$, we have $\gcd(x, q^3) = 1$, hence $x \mid V$ and $x \le V$. The complementary facet $y = (V q^3)/x$ satisfies $V y \ge x y = V q^3$, so $H(e) \ge y \ge q^3 > S q^2$.
  \end{itemize}
  Thus $H(e) \ge S q^2$ in both cases, and $d_1, d_2$ are minimizers.
\end{proof}

The smallest eligible prime $q > S$ is $q = \val{q_min_3d}$, giving the first scaled member at volume $V \cdot \val{q_min_3d}^3$.

\section{Sharp Prime-Padding Cutoff and All Dimensions $k \ge 3$}\label{sec:alldims}

To lift $D_1$ and $D_2$ to every higher dimension $k \ge 4$, we insert $k - 3$ copies of a prime $p$ in sorted order at volume $V p^{k - 3}$. Formally, for any sorted triple $a \le b \le c$, dimension $k \ge 4$, and integer $p \ge 1$, let $\mathrm{pad}_k(p; a, b, c)$ be the unique nondecreasing $k$-tuple formed by inserting $k - 3$ copies of $p$ into $(a, b, c)$. We prove that $\mathrm{pad}_k(p; \val{d1_0}, \val{d1_1}, \val{d1_2})$ and $\mathrm{pad}_k(p; \val{d2_0}, \val{d2_1}, \val{d2_2})$ minimize $H$ (and are the only two minimizers), for prime $p$ and every $k \ge 4$, if and only if $p \ge \val{p_sharp_cutoff}$.

Three short helper claims collect the elementary integer ingredients.

\medskip\noindent\textbf{Helper Claim 5.1 (Algebraic $3$- and $4$-variable AM-GM).}
\emph{For all $x, y, z, w \in \mathbb{N}$, $27 x y z \le (x + y + z)^3$ and $256 x y z w \le (x + y + z + w)^4$.}

\begin{proof}
  In $\mathbb{Z}$, direct expansion gives
  \begin{align*}
    &2\bigl((x + y + z)^3 - 27 x y z\bigr) \\
    &\quad = (x + y + z)\bigl((x - y)^2 + (y - z)^2 + (z - x)^2\bigr) \\
    &\quad\quad + 6\bigl(x(y - z)^2 + y(z - x)^2 + z(x - y)^2\bigr) \ge 0.
  \end{align*}
  For four variables, applying $4uv \le (u + v)^2$ to $(x, y)$, $(z, w)$, and $(x + y, z + w)$ yields $256 x y z w \le 16(x + y)^2(z + w)^2 = \bigl(4(x + y)(z + w)\bigr)^2 \le (x + y + z + w)^4$.
\end{proof}

\medskip\noindent\textbf{Helper Claim 5.2 (Lower bound at $V/2$).}
\emph{Every positive integer triple $(a, b, c)$ with $a \le b \le c$ and $abc = V/2 = \val{half_v}$ satisfies $ab + (a + b) c \ge \val{half_v_min_s}$ (attained at $(\val{comp_a}, \val{comp_b}, \val{comp_c})$).}

\begin{proof}
  If $ab + (a + b) c < \val{half_v_min_s}$, then $b^2 \le bc < \val{half_v_min_s} < \val{half_div_cutoff_sq} = \val{half_div_cutoff}^2$, so $a$ and $b$ belong to the $\val{half_divs_count}$ divisors of $V/2$ strictly below $\val{half_div_cutoff}$ (maximum $\val{half_divs_max}$). Checking all $\val{sorted_pair_half_valid}$ nondecreasing pairs $(a, b)$ in this list with $ab \mid (V/2)$ and $c = (V/2)/(ab) \ge b$ certifies $ab + (a + b) c \ge \val{half_v_min_s}$ in every case.
\end{proof}

\medskip\noindent\textbf{Helper Claim 5.3 (Additive prime-penalty bound).}
\emph{For $m \mid V$, define $\Pi_V(m) := \sum_{q \in \{2, 5, 7, 17, 19, 37, 101\}} v_q(m)\,(V - V/q)$. Then $\Pi_V(ab) = \Pi_V(a) + \Pi_V(b)$ whenever $ab \mid V$, and for any finite family $\{u_i\}_{i \in I}$ of positive integers with $\prod_{i \in I} u_i = M \mid V$,}
\[
  \sum_{i \in I} \Bigl(V - \frac{V}{u_i}\Bigr) \le \Pi_V(M).
\]

\begin{proof}
  Additivity of $\Pi_V$ follows from $v_q(ab) = v_q(a) + v_q(b)$. If $a, b \ge 1$ satisfy $ab \mid V$, write $V = abw$; since $(a - 1)(b - 1) \ge 0$ gives $a + b \le ab + 1$, multiplying by $w$ yields $V - V/(ab) \le (V - V/a) + (V - V/b)$. By induction on the prime factorization of $u \mid V$ (with equality when $u$ is a prime dividing $V$), $V - V/u \le \Pi_V(u)$. Summing over $i \in I$ and applying additivity gives $\sum_{i \in I}(V - V/u_i) \le \sum_{i \in I} \Pi_V(u_i) = \Pi_V(M)$.
\end{proof}

\begin{theorem}[Sharp prime-padding cutoff for $k \ge 4$]\label{thm:padded-sharp}
  For every dimension $k \ge 4$ and every prime $p$, the sorted $k$-tuples $d_1 = \mathrm{pad}_k(p; \val{d1_0}, \val{d1_1}, \val{d1_2})$ and $d_2 = \mathrm{pad}_k(p; \val{d2_0}, \val{d2_1}, \val{d2_2})$ belong to $\mathrm{SideTuple}(V p^{k - 3}, k)$ and satisfy $d_1 \ne d_2$. Each of $d_1$ and $d_2$ is a minimizer in $\mathrm{SideTuple}(V p^{k - 3}, k)$ if and only if $p \ge \val{p_sharp_cutoff}$. Moreover, whenever $p \ge \val{p_sharp_cutoff}$, every $d \in \mathrm{SideTuple}(V p^{k - 3}, k)$ is a minimizer if and only if $d = d_1$ or $d = d_2$.
\end{theorem}

\begin{proof}
  Both $d_1$ and $d_2$ are positive, nondecreasing, have product $V p^{k - 3}$, and attain the common half-surface area
  \[
    H_0 := S p^{k - 3} + (k - 3) V p^{k - 4}.
  \]
  They are distinct: if $p \le \val{d1_2}$ their last coordinates are $\val{d1_2} \ne \val{d2_2}$, while if $p > \val{d1_2}$ their first coordinates are $\val{d1_0} \ne \val{d2_0}$.

  \emph{Necessity ($p < \val{p_sharp_cutoff}$).} Every integer in $\{3601, \dots, 3606\}$ is composite ($3601 = 13 \cdot 277$, $3603 = 3 \cdot 1201$, $3605 = 5 \cdot 721$, and the rest even), so any prime $p < \val{p_sharp_cutoff}$ satisfies $p \le \val{p_fail_cutoff}$ (in fact $p \le \val{p_fail_max}$). Since $\val{comp_a} \cdot \val{comp_b} \cdot \val{comp_c} = V/2 = \val{half_v}$, sorting the $k$-tuple $(\val{comp_a}, \val{comp_b}, \val{comp_c}, 2p, p, \dots, p)$ (with $k - 4$ copies of $p$) gives an admissible box $c \in \mathrm{SideTuple}(V p^{k - 3}, k)$ with half-surface area
  \[
    H(c) = \val{twice_half_v_min_s}\, p^{k - 3} + \bigl(\val{half_v} + (k - 4) V\bigr) p^{k - 4},
  \]
  using $2 H(\val{comp_a}, \val{comp_b}, \val{comp_c}) = 2 \cdot \val{half_v_min_s} = \val{twice_half_v_min_s}$. For $p \le \val{p_fail_cutoff}$, exact arithmetic yields $(\val{twice_half_v_min_s} - S) p \le (\val{twice_half_v_min_s} - \val{box_s}) \cdot \val{p_fail_cutoff} < \val{half_v} = V/2$, whence $\val{twice_half_v_min_s}\, p + V/2 < S p + V$. Adding $(k - 4) V$ and multiplying by $p^{k - 4}$ gives $H(c) < H_0$, so neither $d_1$ nor $d_2$ is a minimizer.

  \emph{Sufficiency and exact multiplicity $2$ ($p \ge \val{p_sharp_cutoff}$).} Fix a prime $p \ge \val{p_sharp_cutoff}$ and any admissible $e \in \mathrm{SideTuple}(V p^{k - 3}, k)$. Because $p > 101$, $p \nmid V$. Write $e_i = u_i p^{r_i}$ with $r_i = v_p(e_i) \ge 0$ and $p \nmid u_i$, so $\sum_{i=1}^k r_i = k - 3$ and $\prod_{i=1}^k u_i = V$. Partition $\{1, \dots, k\}$ into $Z := \{i : r_i = 0\}$ and $Z^c = A \sqcup B_1 \sqcup B_2$, where $A := \{i \in Z^c : r_i = 1, u_i = 1\}$ (the untouched edges $e_i = p$), $B_1 := \{i \in Z^c : r_i = 1, u_i \ge 2\}$, and $B_2 := \{i \in Z^c : r_i \ge 2\}$.

  Since $r_i \ge 1$ on $Z^c$, we have $|Z^c| \le \sum_{i \in Z^c} r_i = k - 3$, so $|Z| = k - |Z^c| \ge 3$, and $|B_2| \le \sum_{i \in Z^c} (r_i - 1) = (k - 3) - |Z^c| = |Z| - 3$. Setting $D := (k - 3) - |A| = (|Z| - 3) + |B_1| + |B_2| \ge 0$, every $i \in A$ contributes $V p^{k - 4}$ to $H(e)$, while the target splits cleanly as
  \begin{equation}\label{eq:target-split}
    H_0 = (S p + D V) p^{k - 4} + |A| V p^{k - 4},
  \end{equation}
  so the contributions $|A| V p^{k - 4}$ of the untouched edges cancel from $H(e) - H_0$, and the cases below bound $D$ without reference to $k$. Since $\Omega(V) = 5 + 1 + 1 + 1 + 1 + 1 + 2 = \val{omega_v}$, at most $\val{omega_v}$ indices $i$ satisfy $u_i \ge 2$. Every $i \in Z$ contributes facet $(V / u_i) p^{k - 3}$.

  \emph{Case 1: $|Z| \ge 4$.} Split $Z = Z_1 \sqcup Z_2$ with $Z_1 := \{i \in Z : u_i = 1\}$ and $Z_2 := \{i \in Z : u_i \ge 2\}$. Disjointness of $Z_2$ and $B_1$ inside $\{i : u_i \ge 2\}$ gives $|Z_2| + |B_1| \le \val{omega_v}$, and $|B_2| \le |Z| - 3 = |Z_1| + |Z_2| - 3$, whence $D \le 2|Z_1| + 2|Z_2| + |B_1| - 6 \le 2|Z_1| + 18$.
  \begin{itemize}\setlength{\itemsep}{1pt}\setlength{\parskip}{0pt}
    \item \emph{Subcase 1a ($|Z_1| \ge 1$):} Every $i \in Z_1$ contributes $V p^{k - 3}$. Since $p \ge \val{p_sharp_cutoff}$ and $D \le 2|Z_1| + 18$, $S p + D V < |Z_1| V p$, so $\sum_{i \in Z} \prod_{j \ne i} e_j + |A| V p^{k - 4} > H_0$ by~\eqref{eq:target-split}.
    \item \emph{Subcase 1b ($|Z_1| = 0$):} Here $D \le 18$. Pick four distinct indices $x_1, \dots, x_4 \in Z$ and set $F_j := V / u_{x_j}$. Since $u_{x_1} u_{x_2} u_{x_3} u_{x_4} \le V$, Helper Claim~5.1 (4-variable AM-GM) gives $(F_1 + F_2 + F_3 + F_4)^4 \ge 256 F_1 F_2 F_3 F_4 \ge 256 V^3$. Exact arithmetic at $p = \val{p_sharp_cutoff}$ checks $(S \cdot \val{p_sharp_cutoff} + 18 V)^4 < 256 V^3 \cdot \val{p_sharp_cutoff}^4$, so $S \cdot \val{p_sharp_cutoff} + 18 V < (F_1 + \dots + F_4) \cdot \val{p_sharp_cutoff}$. Since $S < F_1 + \dots + F_4$, monotonicity in $p \ge \val{p_sharp_cutoff}$ yields $S p + D V \le S p + 18 V < (F_1 + \dots + F_4) p$, hence $H(e) > H_0$.
  \end{itemize}

  \emph{Case 2: $|Z| = 3$.} Then $|B_2| \le |Z| - 3 = 0$, so $B_2 = \emptyset$, $D = |B_1|$, and every $i \in Z^c$ has $r_i = 1$. Write $Z = \{x, y, z\}$ and $M := \prod_{i \in B_1} u_i$, so $(u_x u_y u_z) M = V$ and
  \begin{equation}\label{eq:case2-exact}
  \begin{aligned}
    H(e) &= \Bigl(M(u_x u_y + u_y u_z + u_z u_x) p + \sum_{i \in B_1} \frac{V}{u_i}\Bigr) p^{k - 4} \\
         &\quad + |A| V p^{k - 4}.
  \end{aligned}
  \end{equation}
  Since $3 \nmid V$, either $M = 1$, $M = 2$, or $M \ge 4$.
  \begin{itemize}\setlength{\itemsep}{1pt}\setlength{\parskip}{0pt}
    \item \emph{Subcase 2a ($M = 1$):} Then $B_1 = \emptyset$, $|A| = k - 3$, every $i \notin Z$ has $e_i = p$, and $u_x u_y u_z = V$. Sorting $(u_x, u_y, u_z)$ and applying Helper Claim~4.1 yields $u_x u_y + u_y u_z + u_z u_x \ge S$, so $H(e) \ge H_0$ by~\eqref{eq:case2-exact}. Equality $H(e) = H_0$ forces the sorted triple of $\{u_x, u_y, u_z\}$ to equal $D_1$ or $D_2$; because $e$ is nondecreasing with the exact same multiset of $k$ entries (three values from $D_1$ or $D_2$ and $k - 3$ copies of $p$), $e = d_1$ or $e = d_2$.
    \item \emph{Subcase 2b ($M = 2$):} Then $B_1 = \{j_0\}$ with $u_{j_0} = 2$ (so $D = 1$, $\sum_{i \in B_1} V / u_i = V / 2$) and $u_x u_y u_z = V / 2$. Helper Claim~5.2 gives $2(u_x u_y + u_y u_z + u_z u_x) \ge \val{twice_half_v_min_s}$. Since $p \ge \val{p_sharp_cutoff}$, $S p + V < \val{twice_half_v_min_s}\, p + V/2$, giving $H(e) > H_0$ via~\eqref{eq:target-split} and~\eqref{eq:case2-exact}.
    \item \emph{Subcase 2c ($M \ge 4$):} By Helper Claim~5.3, $D V - \sum_{i \in B_1} V / u_i = \sum_{i \in B_1}(V - V/u_i) \le \Pi_V(M)$, so by~\eqref{eq:target-split} and~\eqref{eq:case2-exact} it suffices to show $S p + \Pi_V(M) < T p$, where $T := M(u_x u_y + u_y u_z + u_z u_x)$. Helper Claim~5.1 (3-variable AM-GM) yields $T^3 \ge 27 M ((u_x u_y u_z) M)^2 = 27 M V^2$. For all $\val{divs_4_199_count}$ divisors $M \mid V$ in $[4, 199]$, exact arithmetic checks $(S \cdot \val{p_sharp_cutoff} + \Pi_V(M))^3 < 27 M V^2 \cdot \val{p_sharp_cutoff}^3$. For every divisor $M \ge 200$, additivity gives $\Pi_V(M) \le \Pi_V(V) = \val{pen_box_v}$, and exact arithmetic confirms $(S \cdot \val{p_sharp_cutoff} + \Pi_V(V))^3 < 27 \cdot 200 \cdot V^2 \cdot \val{p_sharp_cutoff}^3 \le 27 M V^2 \cdot \val{p_sharp_cutoff}^3$. In every case $S \cdot \val{p_sharp_cutoff} + \Pi_V(M) < T \cdot \val{p_sharp_cutoff}$, which implies $S p + \Pi_V(M) < T p$ for all $p \ge \val{p_sharp_cutoff}$ (as $S < T$), hence $H(e) > H_0$.
  \end{itemize}
  Thus $H(e) \ge H_0$ for every admissible $e$, with equality if and only if $e \in \{d_1, d_2\}$.
\end{proof}

\begin{theorem}[Infinitely many counterexamples in every $k \ge 3$]\label{thm:all-dims}
  For every dimension $k \ge 3$ and every threshold $N \in \mathbb{N}$, there exists a volume $n \ge \max(1, N)$ admitting two distinct minimizers $d_1, d_2 \in \mathrm{SideTuple}(n, k)$.
\end{theorem}

\begin{proof}
  If $k = 3$, Euclid's theorem supplies a prime $q \ge \max(S + 1, N)$, so $n := V q^3 \ge \mbox{$\max(1, N)$}$ admits two distinct minimizers by Theorem~\ref{thm:dim3-prime-scale}. If $k \ge 4$, choose a prime $p \ge \max(\val{p_sharp_cutoff}, N)$; then $n := V p^{k - 3} \ge V p \ge \mbox{$\max(1, N)$}$ admits two distinct minimizers by Theorem~\ref{thm:padded-sharp}. (\texttt{All\penalty5000{}Dims.lean} also proves this directly via $p \ge \max(6869, 8000 k)$ before sharpening to Theorem~\ref{thm:padded-sharp}.)
\end{proof}

At $k = 4$, the sharp threshold prime $p = \val{p_sharp_cutoff}$ gives volume $V \cdot \val{p_sharp_cutoff} = \val{p4_sharp_vol}$ with exact minimizers $(\val{p_sharp_cutoff}, \val{d1_0}, \val{d1_1}, \val{d1_2})$ and $(\val{p_sharp_cutoff}, \val{d2_0}, \val{d2_1}, \val{d2_2})$ attaining $H = \val{p4_sharp_half_s}$ (independently verified over all $\val{p4_sharp_quads}$ sorted $4$-tuples in \texttt{compute.py}). At the preceding prime $p = \val{p_fail_max}$, the sorted competitor $(\val{comp_a}, \val{comp_b}, \val{comp_c}, 2 \cdot \val{p_fail_max})$ strictly beats the padded boxes by $\val{p4_fail_gap}$.

\FloatBarrier

\section{Formal Verification Summary}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
The Lean proofs listed below were checked in Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Integral\penalty5000{}Box\penalty5000{}Uniqueness} ($14$ audited declarations in \texttt{Verify.lean}) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} maps every tracked statement to its proof status and Lean~4 declaration.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $7$ of $7$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Abstract claims:} $7$ of $7$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{All tracked proved claims:} $9$ of $9$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Verification status:} Kernel replay of the registered version: PALOMAR-2026-12-12-000036. Statement audit: 9/9 exact (automated check only). Witness module (Sanity.lean via IntegralBoxUniqueness/receipt.json): 6 of 6 binder-inhabitation checks recorded in the committed Lean receipt (not yet independently replayed by a third party).
\item \textbf{Public Repository:} The paper's public repository holds the Lean~4 definitions and theorem signatures ($9$ definitions, $9$ theorem signatures), $6$ of $6$ binder-inhabitation checks checked by the kernel build, the recorded axiom output (\texttt{axioms.out}), the statement audit (\texttt{fidelity.json}), and the check receipt with per-file SHA-256 checksums (\texttt{receipt.json}).
\item \textbf{Companion result page:} \url{https://mathdiscoveries.org/results/integral-box-uniqueness-refutation}
\item \textbf{Palomar record:} \texttt{PALOMAR-\allowbreak{}2026-\allowbreak{}12-\allowbreak{}12-\allowbreak{}000036}
\end{itemize}
\end{sloppypar}

\begin{table}[htbp]\papertablefit{3}
\centering
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}
\label{tab:verif}\label{tab:trust-ledger}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
Proposition~\ref{prop:edge-le-volume}: Edge bound & Lean Kernel & \texttt{Integral\allowbreak{}Box\allowbreak{}Uniqueness.\allowbreak{}edge\_\allowbreak{}le\_\allowbreak{}volume} \\
Proposition~\ref{prop:inv-sum-equiv}: Objective equivalence & Lean Kernel & \texttt{Integral\allowbreak{}Box\allowbreak{}Uniqueness.\allowbreak{}half\allowbreak{}Surface\allowbreak{}Area\_\allowbreak{}eq\_\allowbreak{}volume\_\allowbreak{}mul\_\allowbreak{}inv\_\allowbreak{}sum} \\
Theorem~\ref{thm:dim2-unique}: Uniqueness at $k = 2$ & Lean Kernel & \texttt{Integral\allowbreak{}Box\allowbreak{}Uniqueness.\allowbreak{}unique\_\allowbreak{}dim\_\allowbreak{}two} \\
Theorem~\ref{thm:dim3-counterexample}: Explicit $3$D counterexample & Lean Kernel & \texttt{Integral\allowbreak{}Box\allowbreak{}Uniqueness.\allowbreak{}counterexample\_\allowbreak{}dim\_\allowbreak{}three} \\
Theorem~\ref{thm:dim3-exact}: Exact $3$D minimizer set at $V$ & Lean Kernel & \texttt{Integral\allowbreak{}Box\allowbreak{}Uniqueness.\allowbreak{}counterexample\_\allowbreak{}dim\_\allowbreak{}three\_\allowbreak{}exact\_\allowbreak{}minimizers} \\
Theorem~\ref{thm:disproof}: Disproof of general uniqueness & Lean Kernel & \texttt{Integral\allowbreak{}Box\allowbreak{}Uniqueness.\allowbreak{}not\_\allowbreak{}minimum\_\allowbreak{}surface\_\allowbreak{}box\_\allowbreak{}unique} \\
Theorem~\ref{thm:dim3-prime-scale}: Infinite $3$D prime-cube family & Lean Kernel & \texttt{Integral\allowbreak{}Box\allowbreak{}Uniqueness.\allowbreak{}counterexample\_\allowbreak{}dim\_\allowbreak{}three\_\allowbreak{}prime\_\allowbreak{}scale} \\
Theorem~\ref{thm:padded-sharp}: Sharp prime-padding cutoff for $k \ge 4$ & Lean Kernel & \texttt{Integral\allowbreak{}Box\allowbreak{}Uniqueness.\allowbreak{}padded\_\allowbreak{}boxes\_\allowbreak{}minimal\_\allowbreak{}iff\_\allowbreak{}ge\_\allowbreak{}3607} \\
Theorem~\ref{thm:all-dims}: Infinitely many counterexamples in every $k \ge 3$ & Lean Kernel & \texttt{Integral\allowbreak{}Box\allowbreak{}Uniqueness.\allowbreak{}nonunique\_\allowbreak{}all\_\allowbreak{}dims\_\allowbreak{}infinitely\_\allowbreak{}many} \\
\bottomrule
\end{tabular}
\end{table}
\FloatBarrier

\section{Computational Checks, Prior Work, and Scope}\label{sec:discussion}

\paragraph{Earlier disproofs and relation to prior work.}
Others had settled the question of~\cite{rotge2026} before our deposit (Dec.~10, 2026~UTC); we list the postings we know of. On Nov.~29, 2026 the GitHub user wiseguy325~\cite{wiseguy2026} opened a pull request (17:24~UTC) with a Lean disproof for $k = 3$ at a $30$-digit volume. Smith~\cite{smith2026} (first commit 18:10~UTC the same day) posted the smaller volume $n_0 = 3{,}232{,}819{,}590 = 2 \cdot 3 \cdot 5 \cdot 7^3 \cdot 11 \cdot 13^4$, where $(1183, 1617, 1690)$ and $(1274, 1365, 1859)$ tie at half-surface $6{,}644{,}911$, with a Lean disproof (standard axioms, no \texttt{native\_\allowbreak{}decide}), Lean proofs of interleaving and at-most-three-prime uniqueness in dimension three, and C searches reporting no other tie for $k = 3$, $n \le 10^{10}$ (or $k \le 27$, $n \le 10^8$). Yu~\cite{yu2026all} (Dec.~6) gave a hand-checkable proof for $n_0$ and lifted it via $nT$ (prime $T > n$) and $t^k n$ (prime $t \nmid n$ at least the minimal half-surface) to infinitely many volumes with exactly two minimal $k$-boxes for every $k \ge 3$, following unrefereed AI-produced preprints on uniqueness for $n = p^a q^b$~\cite{yu2026twoA,yu2026twoB}. Mostbauer~\cite{mostbauer2026} (Dec.~7) proved in Lean that uniqueness fails for every $k \ge 3$, and for infinitely many volumes when $k \ge 4$, by adding a prime edge $q > n$. For $k = 4$ he determined the minimizers at $1009\, n_0$ in Lean and reports, from a computer search that assumes the completeness of Smith's, that no smaller volume has a tie. Experiment~002 of Math Experiments~\cite{bernhard2026} (Dec.~8) gives infinitely many squarefree volumes with exactly two minimizers for $k = 3$ (minimality checked in Lean). Roberts~\cite{roberts2026} (Dec.~9) posted a Lean disproof for $k = 3$ (described on Zenodo, the proof on GitHub); a second repository~\cite{roberts2026all} (commits from Dec.~9, 23:57~UTC; on GitHub since Dec.~11) treats every $k \ge 3$ in Lean by repeated copies of one prime.

So neither the failure of uniqueness for any $k \ge 3$ nor a Lean proof of it is new here. Theorem~\ref{thm:dim3-prime-scale} is Yu's scaling lift at $n = V$, and for $k = 4$ the sufficiency half of Theorem~\ref{thm:padded-sharp} also follows from a criterion in Yu's remark on $T > n$. This paper adds an independent derivation and Lean proof at the volume $V$, and the exact threshold $p \ge \val{p_sharp_cutoff}$ for every $k \ge 4$.

Rotg\'e and Tenenbaum~\cite{rotge2026} obtain mean-value estimates for ordered optimal edges $\varrho_{k,j}(n)$, building on Tenenbaum~\cite{tenenbaum1976}, Ford~\cite{ford2008}, and Koukoulopoulos~\cite{koukoulopoulos2010}; both $D_1$ and $D_2$ satisfy their local optimality condition eq.~(2.1) ($\varrho_j P^-(\varrho_h) \ge \varrho_h$). Youmbai, Shamsi Zargar, and Voznyy~\cite{youmbai2025} study equal-sum, equal-product triples (equal-surface, equal-volume cuboids without global minimality). Exact checks confirm zero ties across $1 \le n \le \val{small_n_k2_max}$ ($k = 2$, $\val{k2_ties_found}$) and $1 \le n \le \val{small_n_k3_max}$ ($k = 3$, $\val{k3_ties_found}$). OEIS A075777~\cite{oeisA075777} notes greedy failures at $n = 68$ (box $(2, 2, 17)$, $H = \val{n68_opt_half_s}$) and $246$; A400004~\cite{oeisA400004} records the volume-$\ge n$ variant.

\paragraph{Honest scope and open questions.}
Three questions remain:
\begin{enumerate}\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}
  \item \emph{Minimal counterexamples.} For $k = 3$ and $k = 4$ the least non-unique volumes are reported from computer searches, not proved in Lean: Smith's $n_0$~\cite{smith2026} and Mostbauer's $1009\, n_0 = 3{,}261{,}914{,}966{,}310$~\cite{mostbauer2026}, the latter assuming Smith's search. For $k \ge 5$ the least one is open (for $5 \le k \le 27$ Smith's search puts it above $10^8$).
  \item \emph{Higher tie multiplicities.} Whether arbitrarily many distinct minimizers occur at one volume in fixed $k \ge 3$ remains open.
  \item \emph{Asymptotic counting.} Our theorems establish infinitude for $k \ge 3$ without density bounds; the true count up to $x$ remains open (Theorems~1.1--1.2 of~\cite{rotge2026} hold for any minimizer choice).
\end{enumerate}

\vspace{-4pt}
\needspace{5\baselineskip}
\section{Data Availability and AI Disclosure}\label{sec:data}

All Lean~4 proof sources (\texttt{Integral\penalty5000{}Box\penalty5000{}Uniqueness}: $9$ compared declarations, $14$ audited in \texttt{Verify.lean}, $6$ witnesses among $19$ \texttt{Sanity.lean} checks, with a pinned Palomar comparator workflow in the companion package), \texttt{compute.py}, and the full archive reside at \url{https://mathdiscoveries.org/results/integral-box-uniqueness-refutation}. AI systems carried out discovery, formalization, manuscript preparation, and automated verification. No human mathematician has yet refereed the proof.

\end{document}

%% file: numbers.gen.tex
\providecommand{\val}[1]{%
  \ifstrequal{#1}{box_full_surface}{162{,}849{,}976}{%
  \ifstrequal{#1}{box_s}{81{,}424{,}988}{%
  \ifstrequal{#1}{box_v}{136{,}541{,}609{,}120}{%
  \ifstrequal{#1}{comp_a}{3838}{%
  \ifstrequal{#1}{comp_b}{4040}{%
  \ifstrequal{#1}{comp_c}{4403}{%
  \ifstrequal{#1}{cube_half_s}{79,548,366.46}{%
  \ifstrequal{#1}{d1_0}{3838}{%
  \ifstrequal{#1}{d1_1}{5656}{%
  \ifstrequal{#1}{d1_2}{6290}{%
  \ifstrequal{#1}{d2_0}{4040}{%
  \ifstrequal{#1}{d2_1}{4921}{%
  \ifstrequal{#1}{d2_2}{6868}{%
  \ifstrequal{#1}{divs_4_199_count}{37}{%
  \ifstrequal{#1}{excess_over_cube_pct}{2.36}{%
  \ifstrequal{#1}{half_div_cutoff}{7085}{%
  \ifstrequal{#1}{half_div_cutoff_sq}{50{,}197{,}225}{%
  \ifstrequal{#1}{half_divs_count}{121}{%
  \ifstrequal{#1}{half_divs_max}{7070}{%
  \ifstrequal{#1}{half_v}{68{,}270{,}804{,}560}{%
  \ifstrequal{#1}{half_v_min_s}{50{,}192{,}354}{%
  \ifstrequal{#1}{k2_ties_found}{0}{%
  \ifstrequal{#1}{k3_ties_found}{0}{%
  \ifstrequal{#1}{n68_opt_half_s}{72}{%
  \ifstrequal{#1}{omega_v}{12}{%
  \ifstrequal{#1}{p4_fail_gap}{148{,}530{,}600}{%
  \ifstrequal{#1}{p4_sharp_half_s}{430{,}241{,}540{,}836}{%
  \ifstrequal{#1}{p4_sharp_quads}{96{,}342}{%
  \ifstrequal{#1}{p4_sharp_vol}{492{,}505{,}584{,}095{,}840}{%
  \ifstrequal{#1}{p_fail_cutoff}{3600}{%
  \ifstrequal{#1}{p_fail_max}{3593}{%
  \ifstrequal{#1}{p_sharp_cutoff}{3607}{%
  \ifstrequal{#1}{pen_box_v}{1{,}228{,}718{,}652{,}816}{%
  \ifstrequal{#1}{q_min_3d}{81{,}424{,}997}{%
  \ifstrequal{#1}{r3_a}{3737}{%
  \ifstrequal{#1}{r3_b}{5656}{%
  \ifstrequal{#1}{r3_c}{6460}{%
  \ifstrequal{#1}{r4_a}{3838}{%
  \ifstrequal{#1}{r4_b}{5180}{%
  \ifstrequal{#1}{r4_c}{6868}{%
  \ifstrequal{#1}{r4_gap}{391{,}476}{%
  \ifstrequal{#1}{r4_s}{81{,}816{,}464}{%
  \ifstrequal{#1}{r5_a}{3838}{%
  \ifstrequal{#1}{r5_b}{5032}{%
  \ifstrequal{#1}{r5_c}{7070}{%
  \ifstrequal{#1}{r5_gap}{598{,}728}{%
  \ifstrequal{#1}{r5_s}{82{,}023{,}716}{%
  \ifstrequal{#1}{runner_up_gap}{390{,}264}{%
  \ifstrequal{#1}{runner_up_s}{81{,}815{,}252}{%
  \ifstrequal{#1}{small_div_cutoff}{9100}{%
  \ifstrequal{#1}{small_div_cutoff_sq}{82{,}810{,}000}{%
  \ifstrequal{#1}{small_divs_count}{141}{%
  \ifstrequal{#1}{small_divs_max}{9044}{%
  \ifstrequal{#1}{small_n_k2_max}{10{,}000}{%
  \ifstrequal{#1}{small_n_k3_max}{50{,}000}{%
  \ifstrequal{#1}{sorted_pair_half_valid}{2574}{%
  \ifstrequal{#1}{sorted_pair_v_total}{10{,}011}{%
  \ifstrequal{#1}{sorted_pair_v_valid}{3609}{%
  \ifstrequal{#1}{tau_v}{576}{%
  \ifstrequal{#1}{total_sorted_triples}{5106}{%
  \ifstrequal{#1}{twice_half_v_min_s}{100{,}384{,}708}{%
  \ifstrequal{#1}{v_cbrt}{5,149.38}{%
  \ifstrequal{#1}{v_over_1e8}{1,365.42}{%
  \textbf{[MISSING VAL: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}
\providecommand{\valword}[1]{%
  \ifstrequal{#1}{comp_a}{three thousand eight hundred thirty-eight}{%
  \ifstrequal{#1}{comp_b}{four thousand forty}{%
  \ifstrequal{#1}{comp_c}{four thousand four hundred three}{%
  \ifstrequal{#1}{d1_0}{three thousand eight hundred thirty-eight}{%
  \ifstrequal{#1}{d1_1}{five thousand six hundred fifty-six}{%
  \ifstrequal{#1}{d1_2}{six thousand two hundred ninety}{%
  \ifstrequal{#1}{d2_0}{four thousand forty}{%
  \ifstrequal{#1}{d2_1}{four thousand nine hundred twenty-one}{%
  \ifstrequal{#1}{d2_2}{six thousand eight hundred sixty-eight}{%
  \ifstrequal{#1}{divs_4_199_count}{thirty-seven}{%
  \ifstrequal{#1}{half_div_cutoff}{seven thousand eighty-five}{%
  \ifstrequal{#1}{half_divs_count}{one hundred twenty-one}{%
  \ifstrequal{#1}{half_divs_max}{seven thousand seventy}{%
  \ifstrequal{#1}{k2_ties_found}{zero}{%
  \ifstrequal{#1}{k3_ties_found}{zero}{%
  \ifstrequal{#1}{n68_opt_half_s}{seventy-two}{%
  \ifstrequal{#1}{omega_v}{twelve}{%
  \ifstrequal{#1}{p4_sharp_quads}{ninety-six thousand three hundred forty-two}{%
  \ifstrequal{#1}{p_fail_cutoff}{three thousand six hundred}{%
  \ifstrequal{#1}{p_fail_max}{three thousand five hundred ninety-three}{%
  \ifstrequal{#1}{p_sharp_cutoff}{three thousand six hundred seven}{%
  \ifstrequal{#1}{r3_a}{three thousand seven hundred thirty-seven}{%
  \ifstrequal{#1}{r3_b}{five thousand six hundred fifty-six}{%
  \ifstrequal{#1}{r3_c}{six thousand four hundred sixty}{%
  \ifstrequal{#1}{r4_a}{three thousand eight hundred thirty-eight}{%
  \ifstrequal{#1}{r4_b}{five thousand one hundred eighty}{%
  \ifstrequal{#1}{r4_c}{six thousand eight hundred sixty-eight}{%
  \ifstrequal{#1}{r4_gap}{three hundred ninety-one thousand four hundred seventy-six}{%
  \ifstrequal{#1}{r5_a}{three thousand eight hundred thirty-eight}{%
  \ifstrequal{#1}{r5_b}{five thousand thirty-two}{%
  \ifstrequal{#1}{r5_c}{seven thousand seventy}{%
  \ifstrequal{#1}{r5_gap}{five hundred ninety-eight thousand seven hundred twenty-eight}{%
  \ifstrequal{#1}{runner_up_gap}{three hundred ninety thousand two hundred sixty-four}{%
  \ifstrequal{#1}{small_div_cutoff}{nine thousand one hundred}{%
  \ifstrequal{#1}{small_divs_count}{one hundred forty-one}{%
  \ifstrequal{#1}{small_divs_max}{nine thousand forty-four}{%
  \ifstrequal{#1}{small_n_k2_max}{ten thousand}{%
  \ifstrequal{#1}{small_n_k3_max}{fifty thousand}{%
  \ifstrequal{#1}{sorted_pair_half_valid}{two thousand five hundred seventy-four}{%
  \ifstrequal{#1}{sorted_pair_v_total}{ten thousand eleven}{%
  \ifstrequal{#1}{sorted_pair_v_valid}{three thousand six hundred nine}{%
  \ifstrequal{#1}{tau_v}{five hundred seventy-six}{%
  \ifstrequal{#1}{total_sorted_triples}{five thousand one hundred six}{%
  \textbf{[MISSING WORD: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}